\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{15334B}
\definecolor{teal}{HTML}{006862}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,pdfauthor={}}
\renewcommand{\headrulewidth}{0.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{teal}\leaders\hrule height \headrulewidth\hfill}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{ques}{Question}
\newcommand{\heading}[1]{\par\bigskip{\color{ink}\large\sffamily\bfseries #1\par}\medskip}
\newcommand{\topic}[1]{{\LARGE\bfseries\color{ink}#1\par}\medskip{\sffamily\small\color{teal}\authortext\par}\bigskip}
\newcommand{\authortext}{\textbf{Daniel Pereira de Melo}\\[3pt]
With support from Claude (Anthropic) and Codex (OpenAI)}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\runningtitle}{DISTINCT PRODUCTS IN A PERMUTATION}
\begin{document}
\topic{How few distinct products\\[2pt] can a permutation produce?}
\textbf{Abstract.} Select one entry in every row and column of the $n$ by $n$
multiplication table. We bound the minimum number of different entries
selected. The lower bound relates the multiplicities of selected products to
the concentration of the divisors of their factors. The upper bound comes
from an involution constructed by pairing consecutive primes. In particular,
the minimum is $o(n)$ but grows faster than $n/\log n$.

\heading{1. The question and the bounds}
Write $[n]=\{1,\ldots,n\}$. For a permutation $\sigma$ of $[n]$, set
\[
 P(\sigma)=\{i\sigma(i):i\in[n]\},\qquad M(n)=\min_{\sigma\in S_n}|P(\sigma)|.
\]
For sums the reversing permutation gives a single value. For products,
the primes in $(n/2,n]$ already force $\gg n/\log n$ values, since any
entry contains at most two of these primes for large $n$. Is this the
correct order?

\begin{thm}\label{main}
With natural logarithms, for all sufficiently large $n$,
\[
\boxed{\displaystyle
 \frac{n}{(\log n)^{2-\sqrt2}(\log\log n)^{5/2}}
 \ \ll\ M(n)\ \ll\ \frac{n}{\sqrt{\log n}}.}
\]
In particular $M(n)\log n/n\longrightarrow+\infty$. The upper bound holds
even when the permutation is required to be an involution.
\end{thm}

This is a special case of minimum-label perfect matching \cite{Monnot},
with edge $ij$ in the complete bipartite graph labelled $ij$ (the product).
The labels are prescribed by arithmetic. The classical multiplication
table problem counts all the distinct entries in the table \cite{Ford}.
Here a single perfect matching determines the entries being counted.

The next section gives a short, independent proof of divergence.
Sections 3 and 4 prove the two bounds in Theorem~\ref{main}. Beyond the
references indicated, we use the prime number theorem, Bertrand's postulate
and the classical estimates of Mertens
\[
 \sum_{p\le x}\frac1p=\log\log x+C+o(1),\qquad
 \sum_{p\le x}\frac{\log p}{p}=\log x+O(1),
\]
where $p$ runs over primes. Constants in $\ll$ are absolute.

\newpage
\heading{2. A short proof that the proposed ratio diverges}
\begin{prop}
For all sufficiently large $n$, $M(n)\gg n\log\log n/\log n$.
\end{prop}
\begin{proof}
Put $Z=\exp(\sqrt{\log n})$. Use only the rows
\[
 x=pq\in(n/2,n],\quad p,q\text{ prime},\quad Z\le q\le n^{1/4}.
\]
The representation is unique since $p>n^{3/4}/2>\sqrt n$. The prime
number theorem on $(n/(2q),n/q]$ applies uniformly since $n/q\ge n^{3/4}$.
Thus the number of these rows is
\[
 \gg\frac n{\log n}\sum_{Z\le q\le n^{1/4}}\frac1q
 \gg \frac{n\log\log n}{\log n}.
\]
Discard a row if its partner $\sigma(x)$ contains three distinct prime
factors at least $Z$ whose largest is at most twice their smallest.
Since the partners are distinct, the number discarded is at most
\[
 n\sum_{r\ge Z}\frac1r\left(\sum_{r<s\le2r}\frac1s\right)^2
 \ll n\sum_{r\ge Z}\frac1{r(\log r)^2}
 \ll \frac n{(\log Z)^2}=\frac n{\log n}.
\]
Here $r,s$ are primes. The first estimate follows from the prime counting
upper bound, and summing in dyadic intervals gives the second.

Fix a product $d=x\sigma(x)$. At most two different large primes $p$
can occur in these rows since $(n^{3/4}/2)^3>n^2$ for large $n$.
For fixed $p$, all possible $q$ lie in $(n/(2p),n/p]$. If four distinct
ones occurred, the partner $d/(pq)$ of any one would contain the other
three primes, contrary to retention. Each product therefore accounts for
at most six retained rows, proving the assertion.
\end{proof}

\heading{3. A stronger bound from divisor concentration}
Let $\tau(m)$ count the positive divisors of $m$ and put
\[
 \Delta(m)=\sup_{u\in\mathbb R}\#\{d\mid m:e^u<d\le e^{u+1}\}.
\]
We use the estimate of de la Bret\`eche and Tenenbaum
\cite[Theorem 1.1]{BT}, improving the bound of Koukoulopoulos and Tao
\cite{KT},
\begin{equation}\label{delta}
 \sum_{m\le n}\Delta(m)\ll n(\log\log n)^{5/2}.
\end{equation}

\newpage
For $I=(n/2,n]\cap\mathbb Z$ and $i\in I$, write $r_i$ for the number of
$j\in I$ with $j\sigma(j)=i\sigma(i)$. For every such $j$, let
$g=\gcd(i,j)$. Then $j/g$ divides $\sigma(i)$ and belongs to
$(n/(2g),n/g]$. This interval has multiplicative width $2<e$. Each
$g\mid i$ therefore allows at most $\Delta(\sigma(i))$ choices for $j$,
so $r_i\le\tau(i)\Delta(\sigma(i))$. Counting one per product on $I$ and
applying Cauchy--Schwarz gives
\begin{equation}\label{CS}
 |P(\sigma)|\ \ge\ \sum_{i\in I}\frac1{r_i}
 \ \ge\ \sum_{i\in I}\frac1{\tau(i)\Delta(\sigma(i))}
 \ \ge\ \frac{\left(\sum_{i\in I}\tau(i)^{-1/2}\right)^2}
 {\sum_{m\le n}\Delta(m)}.
\end{equation}
The last step uses injectivity of $\sigma$.

\begin{lem}
With $z=1/\sqrt2$, we have $\sum_{i\in I}\tau(i)^{-1/2}
\gg n(\log n)^{z-1}$.
\end{lem}
\begin{proof}
Give each squarefree $a$ composed of primes at most $n^{1/10}$ weight
$w(a)=z^{\omega(a)}/a$, where $\omega$ counts distinct prime factors.
Their total weight is
\[
 W=\prod_{p\le n^{1/10}}(1+z/p)\asymp(\log n)^z.
\]
The weighted mean of $\log a$ is
$\sum_{p\le n^{1/10}} z\log p/(p+z)\le (z/10)\log n+O(1)$.
Thus at least half the weight has $a\le n^{1/4}$ for large $n$.
For each such $a$, take primes $p\in(n/(2a),n/a]$. There are
$\gg n/(a\log n)$ choices, and each $i=ap$ occurs only once, since
$p>\sqrt n$. Moreover $\tau(i)^{-1/2}=z^{\omega(a)+1}$.
Summing gives the claim.
\end{proof}
Combining the lemma with \eqref{delta} and \eqref{CS} proves the lower
bound in Theorem~\ref{main}.

\heading{4. An involution from pairs of primes}
Pair the primes in order, $(2,3),(5,7),(11,13),\ldots$. Throughout this
section $(p,q)$ denotes one such pair, with $p<q$. We first give a
uniform bound for integers that avoid the larger primes of these pairs.

\newpage
\begin{lem}\label{sieve}
Let $2\le B\le n$ and let $E_B$ be the set of positive integers divisible
by none of the $q$ with $p\ge 2B$. In any interval $J\subseteq(0,n]$
of length $\sqrt n\le H\le n$,
\[
 |E_B\cap J|\ll H\,R_B,\qquad
 R_B=\sqrt{\frac{\log(2B)}{\log n}}.
\]
\end{lem}
\begin{proof}
Here are details of the elementary upper-bound sieve used for uniformity.
Take $L=n^{1/10}$ and let $T$ consist of the excluded primes
$q\le n^{1/100}$. Let $\mathcal D$ be the squarefree integers $d\le L$
supported on $T$, including $1$, and $G=\sum_{d\in\mathcal D}1/\varphi(d)$.
In the unrestricted product $\prod_{q\in T}(1+1/(q-1))$ the weighted
mean of $\log d$ is $\sum_{q\in T}\log q/q\le(\log n)/100+O(1)$.
At least half its mass remains below $L$ for large $n$. Hence
\[
 G\gg\prod_{q\in T}(1-1/q)^{-1}\gg 1/R_B.
\]
Indeed the reciprocal sum over the larger primes of consecutive pairs is
half the total prime reciprocal sum in the range, up to $O(1)$ by
telescoping the differences $1/p-1/q$. Endpoint pairs cost $O(1)$.
Mertens' estimate gives the assertion when $2B\le n^{1/100}$, and
$G\ge1$ suffices otherwise.

For $r\in\mathcal D$ put $y_r=\mu(r)/(\varphi(r)G)$, and define
$\lambda_d=d\sum_{r\in\mathcal D,\ d\mid r}\mu(r/d)y_r$.
Thus $\lambda_1=1$, $|\lambda_d|\le d$, and by inversion
$\sum_{d\in\mathcal D,\ r\mid d}\lambda_d/d=y_r$.
The square of $\sum_{d\in\mathcal D,\ d\mid m}\lambda_d$ is $1$ on $E_B$.
Counting multiples in $J$ gives
\[
 |E_B\cap J|\le H\sum_{d,e\in\mathcal D}
 \frac{\lambda_d\lambda_e}{\operatorname{lcm}(d,e)}
 +O(L^4)=H/G+O(L^4).
\]
For the equality, expand $\gcd(d,e)=\sum_{r\mid d,\ r\mid e}\varphi(r)$
to obtain $\sum_r\varphi(r)y_r^2=1/G$ for the quadratic form.
Since $L^4=n^{2/5}$, the error is absorbed.
\end{proof}

\textbf{Construction.} Partition the positive integers by all the totals
$t_p=v_p(m)+v_q(m)$, where $v_p$ denotes the exponent of $p$.
Each class is a finite Cartesian product of choices
$(v_p,v_q)=(a,t_p-a)$ with $0\le a\le t_p$. Discard classes missing $[n]$.
Whenever a class extends past $n$, split it by fixing $a$ for the smallest
still free $p$ with $t_p>0$. Keep only children meeting $[n]$, and repeat.

\newpage
Each retained branch terminates, since only finitely many totals are
positive. On each terminal class, interchange $v_p$ and $v_q$ at every
free pair, leaving fixed coordinates unchanged. This is an involution.
Its product with the input is constant throughout that class, since the
exponents of both primes in a free pair become $t_p$ in the product.
It remains to bound the number of terminal classes by counting their
distinct minima $m$.

For example, the root class with $t_2=2$, $t_5=1$ and all other totals
zero consists of $20,28,30,42,45,63$. At $n=50$ the split at $(2,3)$
gives $\{20,28\}$, $\{30,42\}$ and $\{45,63\}$. The first two classes
are complete. The last splits at $(5,7)$, leaving the singleton $\{45\}$.

\textbf{Counting the minima.} An unsplit class has minimum containing
no larger member $q$ of any pair. Lemma~\ref{sieve} with $B=2$ counts
$O(n/\sqrt{\log n})$ such minima. For each other minimum let $B$ be the
power of two with $B\le p<2B$ for the last split pair. Then $B\le n$
and $m\in E_B$, since the exponents of every later free pair are
concentrated on its smaller prime in the minimum. The parent extended
past $n$, so
\[
 \log(n/m)< S_B(m):=\sum_{(p,q):\,p\ge B}
 (v_p(m)+v_q(m))\log(q/p).
\]
Indeed the right side bounds the log ratio of any two members of the
parent. For $\log(n/m)\le B^{-1/2}$, Lemma~\ref{sieve} gives
$O(n R_B/\sqrt B)$ minima by using the interval $(n-n/\sqrt B,n]$
(with an endpoint included if needed).

For the others we bound $\sqrt B\sum_{m\le n,\ m\in E_B} S_B(m)$.
Expand each $v_r$ as a sum over powers $r^a$, $a\ge1$, for $r=p,q$.
If $r^a\le\sqrt n$, then $m/r^a\in E_B$ and Lemma~\ref{sieve} gives at
most $O(n R_B/r^a)$ multiples. By $q<2p$ and telescoping,
\[
 \sum_{p\ge B\ {\rm paired}}\log(q/p)
 \sum_{r\in\{p,q\}}\sum_{a\ge1}r^{-a}
 \ll\sum_{p\ge B\ {\rm paired}}\frac{q-p}{p^2}\ll 1/B .
\]
For $r^a>\sqrt n$ use $n/r^a$ instead. The weighted reciprocal sum
over these powers is $O(\min(B^{-1},n^{-1/4}))$. The first bound follows
above. For the second, pairs with $p>n^{1/4}$ contribute $O(n^{-1/4})$
by the same telescoping, and each remaining pair contributes
$O(n^{-1/2})$ by a geometric series. The resulting count per $B$ is
\[
 \ll n R_B B^{-1/2}+n\sqrt B\min(B^{-1},n^{-1/4}).
\]
Summing over dyadic $B$ gives $O(n/\sqrt{\log n}+n^{7/8})$, splitting
the second sum at $n^{1/4}$. Indeed $\sum_{j\ge1}\sqrt{j+1}\,2^{-j/2}$
converges, and the second sum is geometric on each side of the split.
This proves the upper bound. \hfill$\square$

\newpage
\heading{5. Small values and the remaining question}
The first 44 values below are the optima reported by a mixed-integer
solver. The proof of Theorem~\ref{main} is independent of these values.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{r|rrrrrrrrrrr}
$n$ &\multicolumn{11}{c}{$M(n)$ in ascending order of $n$}\\ \hline
1--11 &1&1&2&2&2&2&3&3&4&3&4\\
12--22&4&4&4&5&5&5&5&6&5&6&6\\
23--33&7&7&7&7&7&8&8&8&8&8&9\\
34--44&9&9&9&9&9&10&10&10&10&11&11
\end{tabular}
\end{center}
The drop from $9$ to $10$ can be verified without optimization software.
A direct exhaustive check of the $9!$ permutations, provided
in the supplement, gives $M(9)=4$. At $n=10$ the permutation
$(8,4,10,2,6,5,9,1,7,3)$ in one-line notation gives $\{8,30,63\}$.
The supplement checks $M(10)=3$ by exhaustion as well.

For the general computation select binary variables $y_d$ for allowed
products and minimize $\sum_d y_d$. Require a nonnegative doubly stochastic
matrix $(x_{ij})$ with $x_{ij}\le y_{ij}$, where the subscript of $y$ is
the integer product. Symmetrizing preserves feasibility. Conversely any
feasible support has a perfect matching by Hall's theorem, so this
relaxation of the matching variables is exact. The supplement supplies
witnesses and solver bounds.

As a check on the construction, the involution of Section 4 gives
$372$, $3070$, $26\,754$ and $239\,987$ distinct products at
$n=10^3,10^4,10^5,10^6$, respectively. These are feasible counts only.

\begin{ques}
Does $\log(n/M(n))/\log\log n$ converge? Theorem~\ref{main} puts the
lower and upper limits between $1/2$ and $2-\sqrt2$.
\end{ques}

\newpage
\heading{Appendix. Checking the optimum at 44}
A witness in disjoint cycle notation is
\[
\begin{aligned}
 &(1,32)(2,16)(3,40)(4,30)(5,24)(6,20)(7,25)(8,15)\\
 &(9,44)(10,35)(11,36)(12,33)(13,42)(14,39)(17,38)\\
 &(18,22)(19,34)(21,26)(23,37)(27,28)(29,31)(41,43).
\end{aligned}
\]
Its product set is $\{32,120,175,350,396,546,646,756,851,899,1763\}$.

\textbf{An integer certificate for $M(44)=11$.} The witness uses eleven
products. A binary tree with $2523$ nodes rules out ten. For any integer
weights $w_i$, a product $d$ has capacity
\[
 C_d=\sum_{i<j,\ ij=d}\max(0,w_i+w_j)
       +\sum_{i^2=d}\max(0,w_i),\qquad i,j\in[44].
\]
Then $\sum_i w_i\le\sum_{d\in P(\sigma)}C_d$ by averaging the permutation
matrix with its transpose and using that every entry is at most one.
At each split a label is required or excluded. Each leaf either requires
more than ten labels or supplies weights for which the required capacities
plus the largest remaining allowed capacities up to ten labels fall short
of $\sum_i w_i$. All checks use integer arithmetic.

The supplement contains the tree in \texttt{M44-certificate.json}.
A node $[d,L,R]$ branches on $d$ with the required branch first.
An array of length $44$ is a weight vector. A null leaf denotes too many
required labels. Run \texttt{python product\_certificate.py check} to
verify the tree and the witness. The solver is used only to generate
the certificate. The other tabulated values above $10$ rely on the solver.

{\small\textbf{Provenance.} The question and initial numerical observations
arose in an AI-assisted exploration using Claude. OpenAI Codex contributed
the arguments, independent computations and drafting. This version awaits
human verification of the proofs, attribution and literature coverage.}

\end{document}